\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{braceex}{23AA}
\fi
\usepackage{xcolor}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Universality of Hamming weight sets}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Universality and Sharp Dimension Bounds for Hamming Weight Sets},
  pdfkeywords={linear codes, weight sets, matroid realization, universality}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\W}{\mathcal W}
\newcommand{\Zc}{\mathcal Z}
\newcommand{\M}{\widehat M}
\newcommand{\Lns}{\mathcal L}
\newcommand{\wt}{\operatorname{wt}}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{\vspace{-30pt}Universality and Sharp Dimension Bounds\\for Hamming Weight Sets}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{\vspace{-28pt}}
\maketitle
\vspace{-10pt}
\begin{abstract}
We prescribe the length, dimension and set of distinct nonzero
Hamming weights of a linear code and vary the ground field.
Over extensions of the rationals the resulting classes of fields
are exactly the point spectra of finite type schemes over the
rationals. The least universal dimension is three for linear codes
and four for projective linear codes. For a simple rank-three
matroid on $n$ elements with $s$ lines of size at least three,
both encodings have length $O((n+s)^3)$, hence $O(n^6)$.
One extra point on each such line lets us recover all incidences
using distinct pair sums and parity. In the projective construction
two pencils force the centre and all occupied directions.
We also classify planar intersection sets containing $2$ and give
a length-$108$ weight set detecting whether $-3$ is a square.
\end{abstract}



\section{Introduction}

Can a list of Hamming weights express the solvability of an arbitrary
system of polynomial equations over $\QQ$? The list, code length and
dimension must be independent of the extension field $F/\QQ$.
The code itself may depend on $F$. No multiplicities of weights
are given. For example, a linear code of length $108$ and dimension
three with weight set
\[
  \{63,66,69,72,81,91,92,93,94,95,96,97,98,108\}
\]
exists over $F$ exactly when $-3$ is a square in $F$
(Example~\ref{ex:quadratic371}).

For a linear code $C\le F^\ell$ put
\[
 \W(C)=\{\wt(c):c\in C\setminus\{0\}\},\qquad
 \Zc(C)=\{\ell-w:w\in\W(C)\}.
\]
A code is \emph{projective} if the columns of a generator matrix
are nonzero and pairwise nonproportional. The \emph{point spectrum}
of a finite type $\QQ$-scheme $Z$ consists of the extensions
$F/\QQ$ for which $Z(F)\ne\varnothing$.

\begin{theorem}[Universality and sharp dimensions]\label{thm:weights371}
For each finite type $\QQ$-scheme $Z$ there are integers
$\ell_3,\ell_4$ and sets $W_r\subseteq\{1,\ldots,\ell_r\}$,
$r=3,4$, such that for every field $F/\QQ$ the following are
equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Z(F)\ne\varnothing$.
\item Some linear $[\ell_3,3]$ code over $F$ has weight set $W_3$.
\item Some projective linear $[\ell_4,4]$ code over $F$ has weight set $W_4$.
\end{enumerate}
Conversely each fixed length, dimension and weight set, with or
without the projectivity condition, defines a point spectrum.
The least dimensions that suffice for all point spectra are three
and four, respectively, for unrestricted and projective codes.
\end{theorem}

The proof has two parts. Section~\ref{sec:coding371} gives the
encodings and the converse. Section~\ref{sec:code372} proves the
remaining lower bound by showing that any instance for a projective
code of dimension three solvable over an ordered field is solvable
over every infinite field. The spectrum of $x^2=2$ distinguishes
$\mathbb R$ from $\QQ$.

\paragraph{The inverse problem.}
Generator matrices identify codes up to monomial equivalence
with projective multisets up to a projective linear transformation
when there are no zero columns \cite{DS}. Shi, Zhu, Sol\'e and Cohen
\cite{Shi} and Alderson and Neri \cite{AN} study the number of
distinct weights over a fixed finite field. Li, Li and Luo
\cite{LLL} study extremal character spectra on flats of various
codimensions. Here we specify the entire set of values and vary
the field. The difficulty is to start with an arbitrary code having
the stated data and recover the required incidences without labels
on the columns.

\paragraph{Why pairs suffice.}
A line containing at least three points can have a very large sum
of column multiplicities. Our method allows two such lines to have
the same sum. We make the two-point lines recognizable by a Sidon
sequence and put one point of odd multiplicity on each longer line.
The two-point lines then determine which odd point belongs to
each original pair. For projective codes we realize multiplicities
by distinct points on concurrent lines in space. We include the
centre in the support and force its presence in every realization
by three large plane counts.

The input comes from Cartwright's scheme form of Mn\"ev universality
\cite[Theorem 5.3]{Cartwright371}. The encoding works directly on
arbitrary simple rank-three matroids. A separate incidence
construction in Section~\ref{sec:incidence371} shows that the
universality statement for matroids persists when every line has
size at most three, each point belongs to at most six three-point
lines and all sufficiently small restrictions are representable
over every infinite field.

\section{From a rank-three matroid to two weight sets}\label{sec:coding371}

A realization of a simple rank-three matroid $M$ over $F$ consists
of distinct labelled points spanning $\PP^2(F)$, with exactly the
prescribed dependent triples. We call the rank-two flats of $M$
its lines, including those of size two. A line of size two is
\emph{ordinary}. In this section $F$ is infinite unless specified
otherwise.

\begin{theorem}[Quantitative encoding]\label{thm:short}
Let $M$ have $n$ elements and $s$ lines of size at least three.
There are an integer $R$ and two weight sets depending only on $M$
such that, over each infinite field, each of the following is
equivalent to representability of $M$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A linear $[R,3]$ code has the first weight set.
\item A projective linear $[7R+1,4]$ code has the second weight set.
\end{enumerate}
Here $R=O((n+s)^3)=O(n^6)$. In particular $R=O(n^3)$ on any
class with $s=O(n)$. Over a finite field of size $q$ the
equivalence with \textup{(i)} holds for $q>R$, and that with
\textup{(ii)} holds for $q>(7R+1)^3$.
\end{theorem}

\subsection{Marking the long lines}

For each line $L$ of $M$ of size at least three add one new
element $c_L$, its \emph{marker}. The lines of the enlarged matroid
$\M$ are the sets $L\cup\{c_L\}$, the original ordinary lines
and all remaining pairs not yet on a line. This is a simple
rank-three matroid. Indeed each pair lies on exactly one listed
line, and the original points include a noncollinear triple.
The triples off all listed lines are the bases. To see exchange,
if no element of a second basis could replace a deleted element,
the entire second basis would lie on the line of the retained pair.

A realization of $M$ extends to one of $\M$. Choose the markers
successively on their lines, avoiding all current points and all
intersections with other current secants. Each step forbids only
finitely many points. Deleting the markers gives the converse.
In particular every marker pair is ordinary, and the original
points forming nonordinary pairs with $c_L$ are exactly those of $L$.

Write $m=n+s$, index the elements of $\M$ by $1,\ldots,m$, and let
$\delta_i$ be one for a marker and zero otherwise. Choose a prime
$m<p<2m$ and let $[x]_p$ be the least nonnegative residue.
Using the Erd\H{o}s--Tur\'an Sidon construction \cite{ET}, put
\begin{equation}\label{eq:sidon}
 d_i=2pi+[i^2]_p,\qquad
 w_i=4(20p^2+d_i)+\delta_i,\qquad
 R=\sum_{i=1}^m w_i .
\end{equation}
Write $u=\min_i w_i$ and $U=\max_i w_i$. Since $i<p$,
\begin{equation}\label{eq:bounds}
 80p^2<u\le U<88p^2,\qquad w_{i+1}-w_i\ge4p+3 .
\end{equation}
In particular $u>2m+3$, $3u>2U$ and the gaps exceed $2m$.
The sums $w_i+w_j$ determine the unordered pair. Reduction modulo
four gives $\delta_i+\delta_j$, so the sum $d_i+d_j$ is known.
There is no carry from the residues in base $2p$. Thus $i+j$ and
$i^2+j^2\bmod p$ are known. Since $p$ is odd, these determine
$ij\bmod p$ and hence the two indices as roots over $\FF_p$.
All these calculations concern integer multiplicities, independently
of the characteristic of $F$.

Let $\Lns$ be the lines of $\M$ and set
\begin{equation}\label{eq:light}
 T=\{w_i:1\le i\le m\}\ \cup\
       \left\{\sum_{i\in J}w_i:J\in\Lns\right\}.
\end{equation}
Every element of $T$ is less than $R$, by rank three.

\begin{lemma}[Recovering the marked lines]\label{lem:marked}
Suppose $m$ distinct points in a projective plane are labelled by
the $w_i$. If the set of sums on their secants is precisely the
set of line sums in \eqref{eq:light}, their labelled matroid is $\M$.
\end{lemma}
\begin{proof}
Two-point sums lie in $[2u,2U]$, below all sums on three or more
points. By uniqueness of pair sums every actual ordinary pair must
be prescribed and every prescribed ordinary pair must occur.
For the second assertion use attainment of the prescribed sum.

Any secant containing at least three points has an odd sum,
since its sum comes from an enlarged line with exactly one marker.
It therefore contains a marker. It cannot contain two, since all
marker pairs are ordinary. Now take any original pair $i,j$ on an
original long line $L$. Its actual line contains a marker $c_K$.
Both $i$ and $j$ form nonordinary pairs with this marker, so they
belong to $K$. Uniqueness of the original line on $i,j$ gives $K=L$.
Fixing $i$ and varying $j$ on $L$ puts the whole line on the join
of $i$ and $c_L$. Every outsider forms an ordinary pair with $c_L$,
so nothing else lies there. This recovers every line.
\end{proof}

\subsection{Forcing the support}

\begin{proof}[Proof of Theorem~\ref{thm:short}]
We prescribe zero counts $S$ at length $\ell$, meaning the weight
set $\{\ell-z:z\in S\}$. A full row rank generator matrix without
zero columns represents a spanning multiset of projective points.
The nonzero rows of coefficients acting on the matrix give all
hyperplanes, and hence $\Zc(C)$ is the set of hyperplane counts
with column multiplicities. Conversely $0\in S$ excludes zero
columns. We repeatedly use the fact that over an infinite field a
hyperplane through a given proper subspace can be chosen to avoid
any finite set outside it. In the annihilator of the subspace one
avoids finitely many proper linear subspaces.

\smallskip
\noindent\emph{Dimension three.}
Take $\ell=R$ and $S=\{0\}\cup T$. A realization of $\M$ gives
a code by repeating the column at $i$ exactly $w_i$ times.
Lines isolating a point and lines missing all points exist by
avoidance. Conversely, every occupied point can be isolated and
so has multiplicity at least $u$. Each required count $w_i<2u$
must therefore come from a single point. The points so obtained
are distinct and exhaust the length $R$. The remaining positive
counts, all at least $2u$, are exactly the secant sums. Apply
Lemma~\ref{lem:marked} and delete the markers. In fact the
monomial equivalence classes correspond bijectively to labelled
realizations of $\M$ modulo projective linear transformations,
because the multiplicities identify the labels. Forgetting the
markers need not be injective on these classes.

\smallskip
\noindent\emph{Dimension four: construction.}
Set $a=4R$, $b=2R$ and $\ell=1+a+b+R=7R+1$. Use the set
\begin{equation}\label{eq:planes}
\begin{split}
 S={}&\{0,1,2,3\}\cup(1+T)\cup\{1+a,1+b,1+a+b\}\\
     &{}\cup\{1+a+w_i,1+b+w_i:1\le i\le m\},
\end{split}
\end{equation}
where $1+T=\{1+t:t\in T\}$. Fix a point $O$ in $\PP^3(F)$.
The lines through $O$ form a projective plane of directions,
with its lines corresponding to planes through $O$. In this plane
take the $m$ directions of a realization of $\M$, called light
directions, and two more directions, called heavy, of sizes $a,b$.
Choose the latter successively off all earlier points and secants.
Thus no collinear triple uses a heavy direction.

Include $O$ and place $w_i,a,b$ distinct further points on the
respective lines through $O$. These points can be chosen so that
no three on distinct lines are collinear and no plane missing $O$
contains four points. Indeed, when adding a point on a line
through $O$, avoid earlier points, secants joining points on two
other lines, and planes spanned by earlier triples and missing $O$.
Each forbidden secant or plane meets the current line in at most
one point. A plane missing $O$ cannot take two points from the
same line, so the stated avoidance suffices.

The set spans space since the light directions span their plane.
Planes through $O$ give $1$ plus the sums on direction lines.
These are exactly the required counts from such planes, including
isolated directions and the empty trace. Three points in three
noncollinear directions span a plane missing $O$, giving count
three. The join of any two of them misses $O$ and contains no
further point. By avoidance it gives a plane of count two, and
counts one and zero are obtained likewise.

\smallskip
\noindent\emph{Recovering the two heavy lines.}
Let $D$ be any spanning set of $\ell$ distinct points with
plane counts \eqref{eq:planes}. Every line count is also a plane
count, by avoidance in the pencil on the line. Choose a plane $H$
of count $1+a+b$. There are $R$ points outside $H$. Planes of
counts $1+a$ and $1+b$ cut $H$ in lines whose counts lie in
\[
 [1+a-R,1+a]\qquad\text{and}\qquad[1+b-R,1+b],
\]
respectively. The only allowed values in these intervals are their
right endpoints, since $\max T<R$ and $b+U<3R$. Thus $H$ has
distinct lines $A,B$ of counts $1+a,1+b$. Their counts sum to
$|D\cap H|+1$. It follows that $O=A\cap B$ belongs to $D$ and
$D\cap H$ lies on $A\cup B$. Every other line of $H$ has count
at most two.

\smallskip
\noindent\emph{Recovering the remaining lines.}
For each $i$ select planes $E_i,G_i$ of counts $1+a+w_i,1+b+w_i$.
The trace of $E_i$ on $H$ has count at least $1+3R+w_i>1+b$,
so it is $A$. That of $G_i$ has count greater than two and less
than $1+a$, so it is $B$. In each pencil the selected planes
are distinct, and their sets of points outside $H$ are disjoint
with sizes $w_i$ summing to $R$. Thus we have two partitions.
Write
\[
 z_{ij}=|D\cap(E_i\cap G_j)\setminus H|.
\]
The line $E_i\cap G_j$ meets $H$ exactly at $O$, and joining
it to $A$ or $B$ recovers the two planes. In particular all these
lines are distinct. Their counts $1+z_{ij}$ belong to $S$.

Row $i$ has sum $w_i>2m$, so some entry exceeds two. Any such
entry is a $w_h$ by \eqref{eq:planes}, since it is at most $U$.
There is only one such entry, as $2u>U$. The remaining entries
sum to at most $2(m-1)$, smaller than every gap between labels.
Thus the large entry equals $w_i$. The same argument in columns
shows that it is in column $i$. Consequently $D$ consists of $O$,
the points on the two heavy lines and the $w_i$ further points
on each line $E_i\cap G_i$.

A plane missing $O$ now has count at most $m+2<u$. In the plane
of directions the join of a heavy and a light direction contains
no other occupied direction, by the two partitions. The two heavy
directions span the line corresponding to $H$. A secant of light
directions therefore gives a plane of count between $1+2u$ and
$1+R$. In this interval \eqref{eq:planes} permits precisely one
plus the line sums of \eqref{eq:light}, and each prescribed value
there must occur on such a plane. In particular $1+R$ is absent,
so the light directions span the plane. Lemma~\ref{lem:marked}
recovers $\M$. No uniqueness of the spatial point set is required.

Finally $R<88mp^2<352m^3$, and $3s\le\binom n2$ by counting
pairs on the long lines of $M$. This gives both length bounds.

\smallskip
\noindent\emph{Field sizes for the two encodings.}
Over $\FF_q$ a union of fewer than $q$ proper linear subspaces
cannot cover a vector space, by counting. The marker choices
exclude at most $m+\binom m2<R$ points on each carrier.
In dimension three, avoidance for the code involves at most $R$
points, so $q>R$ suffices in both directions. In dimension four
put $\ell=7R+1$. The two heavy directions can be chosen by
avoiding at most $m+2+\binom{m+2}2<\ell$ points and lines.
For each further point on its prescribed line, earlier points,
secants and planes exclude at most
$\ell+\binom{\ell}2+\binom{\ell}3<\ell^3$ choices on that line.
All remaining avoidance steps, including passage from line counts
to plane counts, involve at most $\ell$ points. This proves the
finite-field claims.
\end{proof}

\begin{remark}[What the cubic estimate measures]\label{rem:cost}
If all sums of two distinct labels must differ, then with
$N=\binom m2$ one has $(m-1)R=\sum_{i<j}(w_i+w_j)\ge N(N+1)/2$.
This explains the cubic cost in $m$ for this choice of labels.
It gives no general lower bound for encodings by weight sets.
\end{remark}

\begin{remark}[Keeping the original labels]\label{rem:direct}
If one wants a bijection in dimension three for $M$ itself,
omit the markers and use, with $m=n$,
\[
 w_i=(2m+1)(2^{m+2}+2^{i-1}),\qquad R=\sum_i w_i .
\]
Compute $T$ on $M$. All subset sums are distinct, by division
by $2m+1$ followed by reduction modulo $2^{m+2}$. Thus every
secant is read directly from its sum. The singleton bounds and
gap estimates used in both support arguments still hold, so
\eqref{eq:planes} works as well. The cost is exponential length.
\end{remark}

\subsection{Point spectra}\label{sec:input}

\paragraph{The normalized input.}
Let $Z$ be affine of finite type over $\ZZ$.
We may replace $Z$ by $Z\times\mathbb A^1$ to include a free
coordinate, without changing point existence over any field.
Write $Z_0$ for this enlarged base. By
\cite[Theorem~5.3]{Cartwright371} the realization space of
a rank-three configuration can be taken to be an open subset of
$\mathbb A^s_{Z_0}$ surjecting onto $Z_0$. To spell out the quotient here,
as in the frame argument of \cite[\S8.3]{Roy371},
one may include the free variable separately in the elementary
presentation. The initial lines for the auxiliary parameter and
this variable in Cartwright's construction meet at a common point.
Two of the other marked points on each give four labelled points
with no three collinear. Sending this frame to the standard frame
identifies the quotient with normalized configurations over the
field itself. For any $F$-point of $Z_0$ the fibre is a nonempty
open of affine space over $F$, hence has an $F$-point if $F$ is
infinite. Conversely every realization maps to $Z_0$. We work with the resulting simple matroid. In general, deleting
loops and all but one element of each parallel class preserves
representability over each field. Thus, over every infinite field, point
existence is equivalent to feasibility of a list specifying the
sign of every triple, with a noncollinear triple ensuring rank three.

\begin{proof}[Proof of Theorem~\ref{thm:weights371}, except for the projective lower bound]
A field point factors through a member of a finite affine open
cover. The disjoint union of the members is affine and has the
same point spectrum. Clearing denominators in a finite presentation
gives an affine scheme of finite type over $\ZZ$ with this spectrum
in characteristic zero. Apply the normalized input and
Theorem~\ref{thm:short}.

For the converse fix the length $\ell$ and dimension $r>0$.
For a generator matrix of full row rank, the zero positions of
a nonzero coefficient row form a proper flat of its column matroid.
Indeed they include every column in the span of the vanishing
columns. Conversely every proper flat arises in this way, by
choosing a linear functional vanishing on its span and avoiding
the finitely many further vanishing conditions. This includes
zero columns, which belong to every flat. Hence the set of zero
counts depends only on the column matroid. Its rank data define
a locally closed matrix stratum, by vanishing and nonvanishing
of minors of all submatrices. Take the finite disjoint union of
the strata with the required set of proper flat sizes. Projectivity
amounts to excluding loops and parallel pairs. Dimension zero,
if allowed, gives only constant conditions.

In ranks one and two every column matroid is determined by its
loops and parallel classes, and is realizable over every infinite
field. No such instance detects even a square root of $-1$.
This proves the unrestricted lower bound. The remaining case
is settled in Corollary~\ref{cor:threshold372}.
\end{proof}

\begin{corollary}[Uniformity for large finite fields]\label{cor:finite}
For an affine scheme of finite type over $\ZZ$, the two instances
constructed from the normalized input detect point existence over
all infinite fields and over all sufficiently large finite fields,
with a single threshold for the given scheme and construction.
\end{corollary}
\begin{proof}
For fixed data these are first-order conditions in the language of
fields. Use a finite presentation for the scheme. For the code,
quantify a full row rank matrix, require that each nonzero
coefficient row give an allowed weight, and require a witness for
each listed weight. Each weight test is a finite disjunction over
sets of zero coordinates. Projectivity is expressed by minors.
If the equivalence failed over finite fields of unbounded size,
the field axioms, the assertion of failure and the sentences
requiring at least $j$ elements for every $j\ge1$ would be finitely
satisfiable. Compactness would give an infinite counterexample.
The argument gives no numerical threshold.
\end{proof}

\section{Two explicit weight sets}

\begin{example}[Four points]\label{ex:toy371}
Over an infinite field, at length $91$ in dimension three take the zero counts
\[
                0,\ 20,\ 21,\ 23,\ 27,\ 47,\ 48,\ 50,\ 64 .
\]
The four smallest positive counts force points of those
multiplicities, exhausting the length. The values $47,48,50$
give the ordinary pairs $14,24,34$, since the pair sums are
distinct and every triple has sum at least $64$. The unique
subset of sum $64$ is $123$. Conversely four points with just
this collinear triple give the stated counts over any infinite field.
\end{example}

\begin{example}[A weight set detecting a quadratic extension]\label{ex:quadratic371}
Over a field $F/\QQ$ there exists a linear $[108,3]$ code with zero counts
\begin{equation}\label{eq:example}
  \{0,10,11,12,13,14,15,16,17,27,36,39,42,45\}
\end{equation}
if and only if $-3$ is a square in $F$.
The eight smallest positive counts again force eight points, now
labelled in the order
\[
       (w_1,\ldots,w_8)=(10,17,11,12,13,16,14,15).
\]
Every pair has sum at most $33$, every triple has sum at least
$33$, and any four points have sum at least $46$. Thus an ordinary
pair must have sum $27$, and a three-point line has sum $36,39,42$
or $45$. The secants through each point partition the other seven
points into singletons and pairs. Hence each point lies on at
least one ordinary line. Its partner is unique by the required
sum, giving exactly $12,36,48,57$.

The triples avoiding those pairs and having an allowed sum are
\begin{equation}\label{eq:eight}
 \underbrace{138,\ 147,\ 156,\ 237,\ 246,\ 258,\ 345,\ 678}
      _{\text{forced triples}},\qquad 178,\ 245,\ 358,\ 467 .
\end{equation}
Indeed the pairs $13,14,15,23,26,28,34,68$ must be nonordinary
and each occurs in just the corresponding one of the first eight
triples. These triples cover the $24$ nonordinary pairs without
repetition, and their sums attain all four required values.

The eight forced triples form the classical M\"obius--Kantor
configuration, the affine plane of order three with one point
deleted. The labels are the nonzero vectors of $\FF_3^2$ in
lexicographic order using $0,1,2$. The relabelling with images
$1,3,2,4,8,7,5,6$ gives the list in
\cite[\S4.2]{CL}, equation (4.4) in the arXiv version. We include the field calculation.
Normalize the first four
points as a projective frame. From $345$ write the fifth as
$(1,1,t)$ with $t\ne0,1$. The intersections
$15\cap24$, $14\cap23$ and $13\cap25$ give points $6,7,8$
respectively, hence the columns
\[
  \begin{pmatrix}
   1&0&0&1&1&t&0&1\\
   0&1&0&1&1&1&1&0\\
   0&0&1&1&t&t&1&t
  \end{pmatrix}.
\]
The determinant at $678$ is $t^2-t+1$. Conversely, reducing the
$56$ triple determinants modulo this polynomial gives zero at exactly
the eight forced triples and values in
$\{\pm1,\pm t,\pm(t-1)\}$ elsewhere. These values are units since
$t(1-t)=1$. Thus a root suffices, and $(2t-1)^2=-3$ gives the
square criterion in both directions.
Repeating the columns with the indicated labels constructs the code.
In particular its prescribed weight set is impossible over $\QQ$
and is attained over $\QQ(\sqrt{-3})$. The same calculation works
over every finite field of size greater than $108$, using the
avoidance bound for the support. The criterion in arbitrary
characteristic is the existence of a root of $t^2-t+1$.
\end{example}

\section{Planar intersection sets and the projective threshold}
\label{sec:code372}

How much of arbitrary point existence can still be expressed if one
forbids repeated projective columns in dimension three? We use the
notation $\mathcal Z(C)=\{n-w:w\in\mathcal W(C)\}$ of
Section~1 for codes of length $n$.
A projective $[n,3]$ code gives a spanning set of $n$ points in a
projective plane. Its zero counts are precisely the line intersection
sizes. A line meeting the set in exactly two points is called ordinary.
Gy\'arf\'as \cite[Theorem~1 and Construction~1]{Gyarfas}
determines the maximum number of distinct line sizes and uses
a related arrangement of lines. Here the entire list is fixed,
and all unintended sizes must be excluded over the specified field.
Even one ordinary line imposes a strong restriction on which fields a
weight-set problem can distinguish.

\begin{theorem}[Classification in the presence of an ordinary line]
\label{thm:ordinary372}
Let $n\ge3$ and let $S$ be a set of integers containing $2$.
Over every infinite field, and over every finite field of size
$q>n^{5/2}$, a projective $[n,3]$ code with $\mathcal Z(C)=S$ exists
if and only if
\begin{equation}\label{eq:ordinary372}
\begin{gathered}
 S=\{0,1,2,d_1,\ldots,d_t\},\qquad n>d_1>\cdots>d_t\ge3,\\
 n\ \ge\ \sum_{i=1}^j d_i-\binom j2
                   \qquad(1\le j\le t).
\end{gathered}
\end{equation}
If $t=0$ the conditions on the $d_i$ are vacuous. Over an ordered field the same
criterion characterizes all realizable sets $S$, without assuming
$2\in S$.
\end{theorem}
\begin{proof}
A line avoiding all points and a line isolating any one point exist
by avoidance, using $q>n$ in the finite case. No line contains all
points. Choose one line for each of the $j$ largest prescribed sizes.
The union of their marked points has at least the stated size since
each pair of lines meets in just one point.

For the construction we first bound $t$. If $t>0$ then
$d_i\ge t+3-i$, so the inequalities in \eqref{eq:ordinary372} give
\[
 n\ge\max_{1\le j\le t}j(t+2-j)
      =\left\lfloor\frac{(t+2)^2}{4}\right\rfloor.
\]
Consequently $t<2\sqrt n$, and also $t\le n-3$ since $d_1<n$.

For sufficiency, the case $t=0$ uses $n$ points in general position.
Otherwise let $k$ be the largest index with $d_k\ge k-1$.
The prefix sums after subtracting the pair counts attain their
maximum at $k$ (possibly also at $k-1$), since the successive differences are $d_j-j+1$. Choose
$t$ lines in general position. Mark all pairwise intersections of
the first $k$. For $j>k$ mark the intersections of line $j$ with
lines $1,\ldots,d_j$, which is possible since $d_{k+1}\le k-1$ when
$k<t$. On line $i\le k$ the number of marks is
\[
              k-1+\#\{j>k:d_j\ge i\}\le d_i.
\]
Indeed if the second term is positive it is at most $d_{k+1}-i+1$,
and $d_i\ge d_{k+1}+k+1-i$ by strict decrease. Fill each of the first
$k$ lines to its required size with further points off all the
other lines. The total used is exactly
$\sum_{i=1}^k d_i-\binom k2$, since all marks on later lines already
lie on the first $k$. Add free points to reach $n$.

Here the choices can be made without creating any collinear triple
outside the prescribed lines. Choose the distinct lines in order,
placing the prescribed intersection marks as each line is chosen.
Postpone all additional points until the lines have been chosen.
Avoid all pair intersections of previous lines. Also avoid the
intersection of any previous line with any distinct secant of the
already marked points. There are at most
$\binom t2+t\binom n2\le tn^2/2<n^{5/2}$ forbidden points.
In a finite plane each point lies on $q+1$ out of $q^2+q+1$
lines. With fewer than $q$ forbidden points there are at least
$q+2$ choices, so previous lines can also be avoided.
A new mark lies on a previous line and can belong to an old secant
only if it is that previous line. Two new marks lie on the new
line, which contains no earlier mark. When adding a point on a
prescribed line avoid all marked points, other prescribed lines and
secants distinct from this line. When adding a free point avoid all
the lines and secants. On a prescribed line there are at most
$n+(t-1)+\binom n2<n^2$ excluded points. For a free point
avoid at most $t+\binom n2<n^2$ lines, using dual counting.
These estimates are sufficient, without claiming an optimal
field-size threshold. For $t=0$
start with three independent points. For $t>0$ the first line
receives at least one additional mark off the other lines, since
$d_1\ge t+2$ and there are at most $t-1$ intersections on it. Joining this point to any point off the
first line gives an ordinary line. Such an outside point exists
because $n>d_1$.

Finally, over an ordered field the Sylvester--Gallai argument works
directly. Choose an affine chart containing the set. Minimize the
positive squared distance from a marked point $P$ to a secant
$\ell$ not through it. The set of such distances is finite and
nonempty since the points span the plane. If $\ell$ has at least
three marks, choose
two of them $Q,R$ on the same closed side of the perpendicular foot,
with $R$ the farther one. The area identity gives
\[
 \frac{\operatorname{dist}(Q,PR)^2}{\operatorname{dist}(P,\ell)^2}
             =\frac{|QR|^2}{|PR|^2}<1
\]
by Pythagoras, a contradiction. Only squared lengths are used.
\end{proof}

\begin{corollary}[The sharp projective threshold]\label{cor:threshold372}
For expressing every finite type point spectrum over $\QQ$ by
one prescribed set of nonzero Hamming weights, the minimum dimension is four
for projective codes and three for unrestricted codes. In fact, for
projective codes of dimension three any instance soluble over even one ordered
field is soluble over every infinite field.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:ordinary372} proves the last assertion, which
excludes the spectrum of $x^2=2$, soluble over $\mathbb R$ and
insoluble over $\QQ$. Together with the construction and the
rank-one and rank-two argument in Section~\ref{sec:input},
this completes the proof of Theorem~\ref{thm:weights371}.
\end{proof}

\section{Universality with bounded incidences}
\label{sec:incidence371}

We now impose restrictions on the input matroid itself. These
restrictions are independent of Theorem~\ref{thm:short}.
Roy \cite[Theorems~1 and~9]{Roy371} gives a linear-size construction with exact
point degree five for the named lines over infinite fields.
The distinction between named incidences and all flats matters here.
As explained in \cite[\S\S2 and~17]{Roy371}, the general
construction allows rich unnamed carriers. The full-matroid
examples of degree four there concern nilpotence, a different
question. The bound of six in Theorem~\ref{thm:sparse371}
counts all three-point lines in the resulting matroid. For the related use of Desargues to test a specified
triple see \cite[\S6.2]{Roy371}. We
make no claim of improving the degree in the named model.
The following lemma eliminates unintended triples. To control
the degrees we will arrange the tests on a graph of bounded degree.

\begin{lemma}[Testing the triangles of a graph]\label{lem:graph371}
Let $G$ be a finite simple graph on at least three vertices. Mark each triangle
positive or negative. The input asks for distinct points $P_i$ of a
projective plane $\PP^2(F)$, with collinearity on positive triangles and
noncollinearity on negative ones. There are no tests on other triples.
Create labels $A_i,B_i$ and $X_{ij}=X_{ji}$ for edges $ij$. Declare
the complete list of collinear triples to be
\begin{equation}\label{eq:edges371}
 \{A_i,A_j,X_{ij}\},\quad\{B_i,B_j,X_{ij}\}\quad(ij\in E(G)),
 \qquad
 \{X_{ij},X_{jk},X_{ki}\}\quad(ijk\text{ positive}).
\end{equation}
These data define a simple rank-three sparse paving matroid.
Realizability is equivalent to feasibility of the input over every
infinite field. Decoding works over every field. A vertex label has
triple degree $\deg_G i$, and $X_{ij}$ has triple degree two plus
the number of positive triangles on $ij$.
\end{lemma}
\begin{proof}
No pair is used twice. Taking all other triples as bases gives basis
exchange, since among two different possible replacements for a
deleted element at most one can form a forbidden triple with the
retained pair. A unique replacement just gives the second basis.
There are at least six labels, and the triples of endpoints
include a basis. Each pair extends to a basis and the only
three-element circuits are the listed triples, all of which are
flats. This proves the sparse paving assertion. The degree counts
follow from the list.

Dualize the input points to distinct lines $H_i$. Choose $A_i,B_i$
independently and generically on $H_i$, and put
\[
 X_{ij}=(A_i\times A_j)\times(B_i\times B_j),\qquad
 H_i=A_i\times B_i
\]
in homogeneous coordinates. With brackets denoting determinants
of three columns, the identity is
\begin{equation}\label{eq:desargues371}
 [X_{ij},X_{jk},X_{ki}]
   =[A_i,A_j,A_k][B_i,B_j,B_k][H_i,H_j,H_k].
\end{equation}
To verify it take the $A$ columns to be the coordinate vectors and
write the $B$ columns as $a,b,c$. Both sides equal
$(a_2 b_3 c_1-a_3 b_1 c_2)[a,b,c]$. Under a simultaneous change $g$ of coordinates
each $X$ transforms by $(\det g)g$, so both sides scale by
$(\det g)^4$. Density over the rationals gives a
polynomial identity over $\ZZ$, valid also in characteristic two.

We check that there are no unintended collinearities.
A general endpoint avoids any prescribed finite family of fixed
lines other than its own. With $A_j,B_j$ fixed generally, varying
$A_i,B_i$ on $H_i$ makes $X_{ij}$ range over a dense open of the
plane: project a general point back onto $H_i$ from $A_j$ and $B_j$.
Thus the edge labels avoid any such finite family generically. Labels are
pairwise distinct, using a private endpoint index for two distinct
edges, and the fixed lines for endpoint versus edge. If an index
occurs just once in three labels and occurs in an edge, that edge
point moves densely with the other two labels fixed. If it occurs
in an endpoint, that endpoint moves along a line which does not
contain the other two generically. When there is no such index,
three distinct edges must form a triangle. Two distinct edges and
one endpoint have at least three indices and only five occurrences.
One edge and two endpoints leave just the two prescribed triples or
a mixed pair $A_i,B_j$ or $B_i,A_j$. In a mixed case the proposed
line meets the corresponding $A$-side at its endpoint, distinct
from $X_{ij}$. Three endpoints alone always have a single-use index.
This exhausts the possibilities and proves exactness by
\eqref{eq:desargues371}. Finitely many nonempty open conditions on
a product of projective lines hold simultaneously over an infinite
field.

Conversely the endpoint pairs define distinct $H_i$, since no
three endpoints are collinear. Both side lines defining an $X_{ij}$
are distinct and its position is forced. The two endpoint
determinants in \eqref{eq:desargues371} are nonzero. Dualizing
$H_i$ therefore recovers all tested signs.
\end{proof}

\paragraph{An additional sparsity property.}
Applying Lemma~\ref{lem:graph371} to all triples of the
normalized input on a complete graph preserves its spectrum and
bounds line sizes by three. It need not bound the triple degree.
We record a stronger conversion for which local representability
is uniform in the field. For comparison, Hiraishi and Moriyama
\cite{HM} obtain rank-three excluded minors for rational
representability that are representable over a prescribed quadratic
extension. Here we prescribe a point spectrum and require all
restrictions up to a fixed size to work over all infinite fields.
We do not require representability of every proper minor.

\begin{theorem}[Bounded incidences and locally realizable restrictions]
\label{thm:sparse371}
For every affine scheme $Z$ of finite type over $\ZZ$ and integer
$k\ge1$ there is a simple rank-three matroid $M$ with the following
properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every line has at most three elements. Every element is on at
most six three-element lines.
\item For every infinite field $F$, and for all sufficiently large
finite fields, $M$ is representable over $F$ if and only if
$Z(F)\ne\varnothing$.
\item Every restriction of $M$ to at most $k$ elements is representable
over \emph{every} infinite field, independently of $Z$.
\end{enumerate}
For fixed $k$ the conversion from a list of signed triple tests on
distinct points has size linear in the number of labels and tests.
\end{theorem}
The proof is in Appendix~\ref{sec:bounded}. The threshold in (ii)
may depend on $Z$ and $k$. In (iii) the representation may depend
on both the restriction and the field.

In particular, if this matroid has $N$ elements, it has at most
$2N$ three-element lines by double counting. Both encodings of
Theorem~\ref{thm:short} consequently have length $O(N^3)$.

\appendix
\section{Bounded incidences and small restrictions}\label{sec:bounded}

\begin{proof}[Proof of Theorem~\ref{thm:sparse371}]
Start with the normalized input of Section~\ref{sec:input}. Specify the
signs of all triples. We describe the conversion for any list of
signed tests on $n\ge3$ distinct points, using the dual lines $H_i$
for those points. All the vertices described next are distinct
labels in an intermediate graph $G$.

\smallskip
\noindent\emph{Placing the lines.}
On an ordered list, the square of a path joins indices at distances
one and two. Mark its consecutive triples positive. This forces
the entire list onto a line. An attachment to a consecutive pair
means adding both edges from a new vertex and marking that triangle
positive. Take a path square on $b_1,\dots,b_{2n}$ on a line $L$.
Attach $t_i$ to $b_{2i-1},b_{2i}$. For each $i$ use another path
square on
\[
                  t_i,f_{i,1},\ldots,f_{i,r_i}
\]
on $H_i$, with $r_i\ge2$. Add the edge $b_{2i-1}f_{i,1}$ and mark
the triangle with $t_i$ negative. Thus $H_i\ne L$, and distinct
$t_i$ force distinct $H_i$. In the forward construction choose $L$
avoiding all pair intersections, take $t_i=L\cap H_i$, and choose
the remaining path points generally.

\smallskip
\noindent\emph{One test.}
For a test on $i,j,h$ use six private endpoints $A_s,B_s$ for
$s\in\{i,j,h\}$, each attached to its own consecutive pair of
$f$ vertices on the corresponding path. All such pairs are disjoint.
Leave an initial gap as specified below. In particular no private
endpoint is attached at $f_{i,1}$.
Use three new side intersections $X_{ij},X_{jh},X_{hi}$.
Add the edges of each of the six side triples in
\eqref{eq:edges371}, marking those triples positive. Add the three
edges on the $X$ labels and mark that triangle with the requested
sign. Mark every as yet unmarked graph triangle negative.
Within a block, the only triangles besides the six sides and the
triangle on the $X$ labels are the two endpoint triangles and
triangles consisting of a corner and the two adjacent side
intersections. There are six of the latter, one at each corner. They are
negative because the two sides meet
only at the corner. There are no other mixed triangles: attachments
use disjoint pairs, a private endpoint has no other path neighbors,
and the sole edge between the two paths at $i$ apart from edges at
$t_i$ is $b_{2i-1}f_{i,1}$. Formula~\eqref{eq:desargues371} and the
generic choices just proved verify the forward construction. Private
blocks can be chosen successively avoiding all earlier points.
Conversely the two sides for any pair cannot coincide: such a line
would contain both endpoint pairs and force two distinct $H_s$ to
coincide. Hence every side intersection is forced. The negative
endpoint triangles and \eqref{eq:desargues371} recover the requested sign.

\smallskip
\noindent\emph{All triples and the degree bound.}
Apply Lemma~\ref{lem:graph371} to this intermediate graph, with fresh
labels. Every path vertex has at most four path neighbors, one
attachment and one extra neighbor from a negative test, with $t_i$
having at most four neighbors in total. Each private endpoint has
four neighbors in the block and two on the path, each side
intersection has six in the block. Any edge belongs to at most
three positive triangles: a path edge has at most two path triangles
and one attachment, and an edge in a private block has at most one
positive triangle. Thus the final bound is six. In particular the
long lines used in defining $G$ are absent from the final matroid.

\smallskip
\noindent\emph{Small restrictions.}
On each $f$ path with attachments put exactly $5k+5$ unused
vertices before the first attachment pair and between successive
pairs. End the path at the last pair. If there is no attachment
on that path, take $r_i=2$ and make no cuts there.
Fix any set $U$ of at most $k$ final labels. Let $I$ consist of
the indices of its endpoint labels and both indices of each of
its edge labels. Thus $|I|\le 2k$, even if $U$ contains only edge
labels.

In every gap delete two consecutive path vertices outside $I$,
keeping the first two $f$ vertices in the initial gap. This is
possible because even after reserving those two vertices there
are at least $5k+3$ positions, hence at least $2k+1$ disjoint
adjacent pairs to choose from. No path edge crosses such a cut.
Each surviving path segment beyond the first cut therefore
contains at most one attachment pair. We refer here to segments
formed by path edges alone.

Choose arbitrary distinct carrier lines and a baseline avoiding
all their pair intersections. Realize the baseline and initial
segments as above, keeping the negative tests at the starts.
Realize each private block independently with three fresh carriers
concurrent or nonconcurrent according to its sign. For each
remaining segment containing an attachment pair, put its vertices
on a fresh line through the corresponding private endpoint.
Segments without attachments may use arbitrary fresh lines.
At each step avoid the finitely many old points when choosing new
labels. The triangle list above shows that the resulting distinct
points satisfy every surviving test. No condition on other triples
is needed at this intermediate stage. The construction therefore works even if the
original signed tests have no simultaneous solution.

Restrict these points to $I$. Apply Lemma~\ref{lem:graph371}
to the induced signed graph $G[I]$, adjoining isolated vertices
if there are fewer than three indices. Its final configuration
contains every label in $U$. Indeed a listed triple consists of
two endpoints and their edge, or of the three edges of a positive
triangle. Both rules on $U$ are unchanged under passage to $G[I]$.
All pairs are independent in both configurations, so agreement
on triples implies agreement of the restrictions, even for rank
less than three. No representation of the entire matroid was used.

For $h$ tests there are $6h$ private endpoints. Thus the total
path length is $O((k+1)(n+h))$. The graph has bounded degree, so
its edges and the final labels satisfy the same bound.

\smallskip
\noindent\emph{Uniformity over finite fields.}
Point existence for the fixed affine scheme is a first-order
sentence in the language of fields, using its finite presentation.
Representability of this fixed matroid is also first-order: use
a $3\times |M|$ matrix of variables and prescribe, for every
three-element set, whether its determinant vanishes.
These sentences agree over every infinite field. The compactness
argument of Corollary~\ref{cor:finite} gives the uniform assertion.
\end{proof}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
OpenAI's ChatGPT assisted with literature searches, comparisons
with related work, development and checking of mathematical arguments,
construction of examples, computational checks and editing of the
exposition.

\needspace{20\baselineskip}

\end{document}